\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amsthm,amssymb,hyperref}
\hypersetup{hidelinks,pdftitle={A spectral transition for finite-time Laplace Gram matrices},pdfauthor={Sultan Zhanakhmetov}}
\newcommand{\LT}{\mathsf{L}}
\newcommand{\Ai}{\operatorname{Ai}}
\newcommand{\E}{\mathbb E}
\newcommand{\HS}{\mathrm{HS}}
\newtheorem{corollary}{Corollary}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\theoremstyle{remark}
\newtheorem{remark}{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\,d}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\mc}{\mathcal C}
\newcommand{\ml}{\mathcal L}
\newcommand{\eps}{\varepsilon}
\newcommand{\om}{\omega}

\allowdisplaybreaks
\title{A spectral transition for finite-time\\ Laplace Gram matrices}
\author{Sultan Zhanakhmetov\\[-1pt]\small\href{https://orcid.org/0009-0001-4191-7689}{ORCID 0009-0001-4191-7689}}
\date{30 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We compare Gram matrices of decaying exponentials on a finite interval of length $\tau n$ and on the half-line. For positive bi-Lipschitz grids we identify the critical time at each interior spectral fraction. Above it, relative eigenvalue errors and distances between leading spectral projectors decay exponentially. Below it, the exponential rate of the eigenvalue increases strictly. A Fourier expansion converts the time cutoff into a density constraint on a second charge. Eliminating that charge gives a scalar penalty. At the transition the minimum energy has a cubic excess and its mass derivative has a quadratic excess. We compute the latter coefficient under a single-interval hypothesis at the given mass. In the critical window we study the ratio of the sums of principal minors of order $k$. For arbitrary distinct nodes in a fixed positive interval, this ratio has a Tracy--Widom approximation with explicit spectral projector centering and error $O(k^{-1/3})$. Centering by the mean of the conditional centers improves the error to $O(k^{-2/3})$.
\end{abstract}

\section{Introduction}
How long must a finite observation last to recover a prescribed fraction of the spectrum of a Laplace Gram matrix? The answer depends on the spectral fraction $q$. At observation time $T=\tau n$, the critical value $\tau_c(q)$ increases strictly with $q$. Above it the maximum relative error among the first $k$ eigenvalues and the distance between the leading spectral projectors decay exponentially for $k/n\to q$. Below it the $k$th eigenvalue is exponentially suppressed. Inverting the threshold gives the recoverable fraction $q_c(\tau)$ (Theorem~\ref{main} and Corollary~\ref{fraction}).

At the threshold the excess energy is cubic in the time deficit. The change in the exponential decay rate of individual eigenvalues is quadratic. Theorem~\ref{critical} identifies its coefficient under an interval condition imposed at a single mass. In the critical window the ratio of minor sums is a mixture of exponential last-passage probabilities with identical row and column parameters. We prove a Tracy--Widom approximation for this mixture with explicit centering (Theorem~\ref{finite}).

\paragraph{Background.}
For a diagonal stable system with decay rates $x_j$ and one input with amplitudes $d_j$, integrating the impulse response against itself gives the time-limited reachability Gramian. The time horizon can affect both eigenvalue decay and numerical rank in balanced truncation \cite{Kurschner}. Lederman and Rokhlin \cite{LR} studied the singular functions and singular values of continuous truncated Laplace transforms. We consider a growing discrete family and let observation time grow linearly with its dimension.

Relative perturbation estimates for eigenspaces include the multiplicative theory of Li \cite{Li}, the relative additive bounds of Truhar and Slapni\v car \cite{TS}, and the relative gap approach of Jirak and Wahl \cite{JW}. Here the worst relative error over all directions can tend to one even while a fixed fraction of the leading modes is exponentially accurate. Our proof uses the trace of an exterior power to measure the part of the perturbation relevant to that fraction.

A related time scale occurs in the observability argument of Koike and Laheurte \cite[Lemma 6.1, (148)--(149)]{KL}. For their exponential family the supremum of the boundary derivative modulus of a finite Blaschke product is twice the sum of reciprocal rates. We use a shifted-line estimate for each selected subset. Its typical reciprocal sum is determined by an equilibrium problem with an upper constraint.

Upper constraints arise naturally in the asymptotics of discrete extremal and orthogonal polynomials \cite{Rakhmanov,DS}. Here Parseval introduces a second grid. We use the constrained imaginary-axis density of Bleher, Delvaux and Kuijlaars \cite{BDK} to evaluate the extra energy explicitly. A separate finite-size analysis uses the Airy kernel of Tracy and Widom \cite{TW}. 

\subsection*{Matrices and limiting functions}
Let $\varphi:[0,1]\to[a,b]$ be an increasing bi-Lipschitz bijection, $0<a<b$, $g=(\varphi^{-1})'$ a.e., and $x_j=\varphi((j+1/2)/n)$ for $0\le j<n$. Let $d_j>0$ with $\max_j|\log d_j|=o(n)$. For fixed $\tau>0$ put $T=\tau n$ and
\[
 C_{ij}=\frac{d_i d_j}{x_i+x_j},\qquad
 \LT_{ij}=d_i d_j\int_0^T e^{-(x_i+x_j)t}\dd t
 =C_{ij}(1-e^{-T(x_i+x_j)}).
\]
Linear independence gives $0<\LT\preceq C$. Order eigenvalues decreasingly from one. Write $\Pi_k$ for the orthogonal projector onto the first $k$ modes when $\lambda_k>\lambda_{k+1}$, with $\Pi_n$ the identity. In the notation of \cite[(1.1)]{relative}, $C=A_n(1)$ and $\LT=A_n(\mathbf1_{[0,T]})$. The cutoff violates the positive-tail hypothesis of that paper. An absolute bound on the discarded tail can be much larger than an interior eigenvalue. Our comparison uses the sum $Z_{n,k}$ of all principal minors of order $k$, as in \cite{relative}. We abbreviate $Z_{n,k}$ to $Z_k$ when $n$ is fixed by the matrix.

Write $\mathcal K_q=\{0\le\mu\le g\,dx:\int d\mu=q\}$ and
\[
 G(x,y)=\log\frac{x+y}{|x-y|},\qquad E(\mu)=\int G\mu\dd\mu,\qquad
 M_\mu(s)=\int\frac{d\mu(x)}{\sqrt{x^2+s^2}},
\]
where $G\mu(x)=\int G(x,y)\dd\mu(y)$. Define
\[
 R_\tau(\mu)=\int_0^\infty s(M_\mu(s)-\tau/2)_+^2\dd s,\quad
 F_\tau(q)=\min_{\mathcal K_q}(E+R_\tau),\qquad F_C(q)=\min_{\mathcal K_q}E.
\]
Write $\mu_{\tau,q}$ and $\mu_q$ for the respective minimizers. Set
$\tau_c(q)=2M_{\mu_q}(0)$ and $S_\tau=F_\tau'$, $S_C=F_C'$.

\begin{theorem}\label{main}
Both minima are unique and both value functions are continuously differentiable on $(0,1)$. If $k/n\to q\in(0,1)$, then
\[
 -n^{-1}\log\lambda_k(\LT)\to S_\tau(q),\qquad
 -n^{-1}\log\lambda_k(C)\to S_C(q).
\]
The difference $S_\tau-S_C$ is positive for $\tau<\tau_c(q)$ and zero otherwise. For $0\le p<q\le1$,
$2(q-p)/b\le\tau_c(q)-\tau_c(p)\le2(q-p)/a$.
If $\tau>\tau_c(q)$, put
\[
 \mathcal J_\tau(q)=\sup_{0<\gamma<a}2\left(\gamma\tau-\int\log\frac{x+\gamma}{x-\gamma}\dd\mu_q(x)\right)>0.
\]
For every $0<c<\mathcal J_\tau(q)$, the projectors are defined for all sufficiently large $n$ and
\[
 1-\lambda_k(\LT)/\lambda_k(C)+\|\Pi_k(\LT)-\Pi_k(C)\|_{\rm HS}=O(e^{-cn}).
\]
\end{theorem}

\begin{corollary}\label{fraction}
For $0<\tau<\tau_c(1)$ let $q_c(\tau)=\tau_c^{-1}(\tau)$. If $k/n\to q<q_c(\tau)$ with $q>0$, the relative and projector estimates of Theorem~\ref{main} hold. If $k/n\to q$ with $q_c(\tau)<q<1$, the eigenvalue ratio equals $\exp[-n(S_\tau(q)-S_C(q))+o(n)]$ with positive rate.
\end{corollary}
This follows immediately from strict monotonicity and the two limits. The fraction describes relative accuracy. Observability at a fixed noise level also depends on the absolute size of the eigenvalues.

To see the distinction, consider the best constant in a uniform relative form bound,
\[
 \eta_n(T)=\sup_{v\ne0}\frac{v^*(C-\LT)v}{v^*Cv}.
\]
For fixed $\tau$, $\eta_n(\tau n)\to0$ precisely when $\tau>\tau_c(1)=2\int_a^b g(x)/x\dd x$ (Section~\ref{global}). On the uniform grid on $[1,2]$ this threshold is $2\log2\simeq1.38629$, whereas $\tau_c(1/2)\simeq0.71852$ and $q_c(1)\simeq0.70468$. Thus at $\tau=1$ the first half of the spectrum is relatively accurate even though $\eta_n\to1$.

Let $\ell_0$ denote the variational level of $G\mu_q$ defined in Section~\ref{level}. We use the following hypothesis only for the exact coefficient. At the given $q$, let $I=[l,r]$ with $a<l<r<b$. Assume $G\mu_q=\ell_0$ on $I$ and $G\mu_q\ne\ell_0$ on $[a,b]\setminus I$. On every compact subinterval of $(l,r)$ both $\mu_q'$ and $g-\mu_q'$ have positive essential lower bounds.

\begin{theorem}\label{critical}
Fix $0<q<1$, let $m_3=\int x^{-3}\dd\mu_q$ and let $\delta=\tau_c(q)-\tau\downarrow0$. Then
\[
 F_\tau-F_C=\frac{\delta^3}{24m_3}+O(\delta^4).
\]
For some $K>0$ and all sufficiently small $\delta>0$,
\[
 \frac{\delta^2}{4b m_3}-K\delta^3\le S_\tau-S_C\le
 \frac{\delta^2}{4a m_3}+K\delta^3.
\]
Under the preceding hypothesis $\tau_c$ is differentiable at $q$ and
\[
 S_\tau-S_C=\frac{\tau_c'(q)}{8m_3}\delta^2+o(\delta^2).
\]
\end{theorem}
These are statements about the limiting functions. The large matrix limit precedes the limit in time. Theorem~\ref{finite} below concerns a different limit, the ratio of sums of minors in a window of width $O(n^{1/3})$ in $T$. It does not assert a relative equivalent for an individual eigenvalue at the critical time.

\section{Fourier minors and compactification}
Let $Z_k(A)$ denote the sum of principal minors of order $k$. Parseval on $[0,T]$ gives $\LT=BB^*$ with
\[
 y_m=2\pi m/T,\qquad B_{jm}=\frac{d_j(1-e^{-Tx_j})}{\sqrt T(x_j+iy_m)},\quad m\in\mathbb Z.
\]
Truncate to $|m|\le N$, apply Cauchy--Binet and the Cauchy determinant formula, then use convergence of the Gram entries and monotone convergence of the nonnegative sums. The result is
\[
 Z_k(\LT)=\sum_{|P|=|Q|=k} A_P
 \frac{\prod_{i<j\in P}(x_i-x_j)^2\prod_{m<m'\in Q}(y_m-y_{m'})^2}
 {\prod_{i\in P,m\in Q}(x_i^2+y_m^2)},\quad
 A_P=T^{-k}\prod_{i\in P}d_i^2(1-e^{-Tx_i})^2 .
\]
Here $Q\subset\mathbb Z$ and $\log A_P=o(n^2)$ uniformly. Assign mass $1/n$ to each chosen point on each grid. Denote the resulting measures by $\mu_P,\nu_Q$ in real coordinates.

Use the chordal kernel $K=-\log D$, where
$D(z,w)=|z-w|/(\sqrt{1+|z|^2}\sqrt{1+|w|^2})$, extended to the sphere. Write $\mathcal I$ for its energy. For neutral charges with finite logarithmic moment we can equally use $-\log|z-w|$, since the one-variable terms cancel. For finite-energy positive measures the mixed energy is finite and the energy of their difference is strictly positive unless they agree. Indeed, for the associated points $u,v$ of the unit sphere,
\[
 K=\tfrac12\sum_{j\ge1}\frac{1}{j}\left(\frac{1+u\cdot v}{2}\right)^j.
\]
Each summand is positive semidefinite by the tensor power expansion. Apply Cauchy--Schwarz to partial sums and pass to the limit on positive measures. Zero energy forces every polynomial moment to vanish, which determines a signed measure on the sphere.

Let $i_\#\nu$ place a real measure on the imaginary axis. We claim
\begin{equation}\label{limit}
 \lim n^{-2}\log Z_k(\LT)=-\inf_{\mu,\nu}\mathcal I(\mu-i_\#\nu),
 \quad \mu\in\mathcal K_q,\quad 0\le\nu\le\tfrac{\tau}{2\pi}dy,\quad \nu(\R)=q .
\end{equation}
For the upper bound let $\mathcal I_n$ omit self-diagonals of the empirical measures. Each summand is exactly
\[
 A_P e^{-n^2\mathcal I_n}
 \prod_{i\in P}(1+x_i^2)^{-1}\prod_{m\in Q}(1+y_m^2)^{-1}.
\]
The exponent $-1$ comes from $(k-1)-k$. The last product sums over $Q$ to at most $(1+T/2)^k/k!$ by integral comparison. There are at most $2^n$ choices of $P$. Take a weak subsequential limit on the sphere along near-minima of $\mathcal I_n$. The mixed kernel is continuous on the separated compact sets. Truncating each self-kernel at height $H$ costs at most $2kH/n^2$ for the omitted diagonal. Let $n\to\infty$ first and then $H\to\infty$. Finite limiting energy excludes an atom at infinity. Counting grid points on intervals gives the two constraints. This proves the upper bound, also when the lower limit of the energies is infinite.

For the reverse bound use the minimizing pair constructed below independently of \eqref{limit}. The second density is $O(|y|^{-2})$ with strict slack on a fixed interval in the tail. Cut off at $|y|=R$ and redistribute the removed mass uniformly on that fixed interval for large $R$. The energies converge by the finite logarithmic moment and uniform local integrability of the logarithm against bounded densities. At fixed $R$, use cells with boundaries $\varphi(j/n)$ and cells centered at the Fourier points of width $2\pi/T$. Round down $n$ times the cumulative mass at each boundary. Each increment is zero or one. Alter $o(n)$ choices for exact cardinality, enlarging the fixed box to provide spare sites. The measures converge weakly. Spacing at least $c_0/n$ bounds the normalized short-range contribution at distances below $\zeta$ by
$O(\zeta\log(1/\zeta)+n^{-1}\log n)$, by summing over neighbor ranks. Away from the diagonal use weak convergence with continuous cutoffs. One summand suffices, first taking $n\to\infty$ and then $R\to\infty$.

\section{Eliminating the imaginary charge}
Fix $\mu$, write $M=M_\mu$, and let $\nu_0$ have density
$v_0(y)=\int x/(\pi(x^2+y^2))\dd\mu(x)$. The Poisson integral of $\log|t-y|$ with parameter $x$ is $\log|x+it|$. This identity also follows by scaling and substituting $y=x\tan\theta$ in the integral. Convolution of the two Poisson kernels adds their parameters, giving the interaction $-\log(x+x')$ for two swept point charges. Consequently
\[
 \mathcal I(\mu-i_\#\nu)=E(\mu)+\mathcal I(\nu_0-\nu).
\]
Indeed the potential of $\mu-i_\#\nu_0$ is constant on the compactified axis in the spherical convention. Continuity there follows from the bounded density in angular coordinates. This argument allows competitors without a logarithmic moment. Infinite self-energy competitors can be discarded.

Set $A=0$ if $M(0)\le\tau/2$, and otherwise solve $M(A)=\tau/2$, uniquely by strict decrease. The candidate is
\begin{equation}\label{density}
 v_A(y)=\int\frac{1}{\pi\sqrt{x^2+A^2}}
 \left(1-\frac{|y|\sqrt{(y^2-A^2)_+}}{x^2+y^2}\right)\dd\mu(x).
\end{equation}
This density is the fixed-first-measure formula of Bleher, Delvaux and Kuijlaars \cite[Theorem 2.1(b), (2.7)--(2.12)]{BDK}. Symmetrize $\mu/q$ with equal weights, take their parameter $a_{\rm BDK}=\tau/(4q)$ and multiply their second measure by $2q$. We verify the formula to compute the exact energy cost.

For $A>0$ the cap is attained on $[-A,A]$. Outside, the fraction in parentheses subtracted from one lies strictly between zero and one. At $A=0$ use $v_0(0)=M(0)/\pi$. The tail is $O(y^{-2})$. For fixed $x$ set $R_x=\sqrt{x^2+A^2}$. The integral of the integrand from zero to $D>A$ is
$(D-U+R_x\arctan(U/R_x))/(\pi R_x)$ with $U=\sqrt{D^2-A^2}$, by substitution. Its limit is $1/2$, giving total mass $q$.

For $s>0$ put $\psi_s(t)=1/\pi$ on $|t|<s$ and
$\psi_s(t)=(1-|t|/\sqrt{t^2-s^2})/\pi$ on $|t|>s$. Its integral is zero. Its ordinary logarithmic potential equals
\[
 U^{\psi_s}(y)=\pi^{-1}\int_0^\infty\log\left|\frac{u^2+s^2-y^2}{u^2-y^2}\right|\dd u
 =\sqrt{(s^2-y^2)_+}.
\]
Pair the two half-lines and substitute $u=\sqrt{t^2-s^2}$ in the second term. The upper cutoff discrepancy is $O(s^2\log D/D)$. The integrals of $\log|1\pm c^2/u^2|$ on the positive half-line are $\pi c$ and zero respectively for $c\ge0$, by parts with a symmetric excision at $c$ for the minus sign.

For fixed $y$, the map $s\mapsto v_s(y)$ is locally absolutely continuous on $[0,\infty)$. Differentiating \eqref{density} gives $\partial_s v_s(y)=M'(s)\psi_s(y)$ for almost every $s>0$. At $s=|y|>0$ the two branches agree and the one-sided inverse square root singularity is integrable. Thus $\beta=\nu_0-\nu_A=\int_0^A(-M'(s))\psi_s\dd s$ in density notation. The exchanges of integration follow from $\psi_s(t)=\psi_1(t/s)$, $\psi_1\in L^1\cap L^{3/2}$ and its quadratic tail decay. The potential of $\beta$ is positive inside the active interval and zero outside. For $\eta=\nu_A-\nu$ we have $\eta\ge0$ on saturation and hence
\[
 \mathcal I(\nu_0-\nu)-\mathcal I(\beta)=2\int U^\beta\dd\eta+\mathcal I(\eta)\ge0.
\]
The constant cancels. For $s\le t$ the mutual energy of $\psi_s,\psi_t$ is $\pi^{-1}\int_{-s}^s\sqrt{s^2-y^2}\dd y=s^2/2$. Writing this as $\int_0^{\min(s,t)}u\dd u$ yields
\[
 \mathcal I(\beta)=\int_0^A u[M(u)-M(A)]^2\dd u=R_\tau(\mu).
\]
This proves the reduction with coefficient one.

\section{The level and individual eigenvalues}\label{level}
Weak compactness and lower semicontinuity give existence. In the coordinate $t=\log x$ the kernel is
\[
 G(x,y)=2\sum_{j\ge0}\frac{\exp(-(2j+1)|\log x-\log y|)}{2j+1}.
\]
Each term is positive definite by Fourier transformation, the first strictly so. Absolute integration of the series against total variations is valid for bounded densities by local logarithmic integrability. Hence $E$ is strictly convex. The penalty is convex. These facts give uniqueness and finish the justification of \eqref{limit}.

Write $\mu_\tau=\mu_{\tau,q}$ and put
\[
 W[\zeta](x)=\int_0^\infty\frac{s(M_\zeta(s)-\tau/2)_+}{\sqrt{x^2+s^2}}\dd s,\quad
 W_\tau=W[\mu_\tau],\quad U_\tau=G\mu_\tau+W_\tau.
\]
The first variation is $2U_\tau$, continuous since the logarithm is uniformly locally integrable and the integral defining $W$ stops by $2/\tau$ for mass at most one. Moving small amounts of mass from occupied to available neighborhoods shows that the supremum of $U_\tau$ on $\supp\mu_\tau$ is at most its infimum on $\supp(g\,dx-\mu_\tau)$. The two nonempty closed sets cover the interval and intersect. Thus the two numbers agree at a unique level $\ell_\tau$. Use $U_0=G\mu_q,\ell_0$ for the unpenalized problem.

For any admissible $\zeta$ of mass $p$, $(U_\tau-\ell_\tau)d(\zeta-\mu_\tau)\ge0$. Convexity gives $F_\tau(p)\ge F_\tau(q)+2\ell_\tau(p-q)$. Conversely fix a neighborhood of a common support point. Add or remove mass $\upsilon>0$ proportionally to the available or occupied measure there. For this fixed neighborhood the remainder is $O(\upsilon^2)$ by quadraticity and the Lipschitz derivative of the squared positive part. Let $\upsilon\downarrow0$ before shrinking the neighborhood. Both slopes equal $2\ell_\tau$. A differentiable convex function has continuous derivative here. The same proof gives $S_C=2\ell_0$.

For $C$ the exact identity
\begin{equation}\label{cauchy}
 \det C_P=\prod_{i\in P}\frac{d_i^2}{2x_i}
 \prod_{i<j\in P}\left(\frac{x_i-x_j}{x_i+x_j}\right)^2
\end{equation}
gives $n^{-2}\log Z_k(C)\to-F_C$ by the same truncation and rounding on the first grid. For either matrix put $\mathcal H(k)=-\sum_{j\le k}\log\lambda_j$. The largest product bounds $Z_k$ from below and $2^n$ times that product bounds it from above. Thus $|\mathcal H(k)+\log Z_k|\le n\log2$. For $m=\lfloor \upsilon n\rfloor$, $0<\upsilon<\min(q,1-q)$, monotonicity gives
\[
 \frac{\mathcal H(k)-\mathcal H(k-m)}{mn}\le-\frac{\log\lambda_k}{n}\le\frac{\mathcal H(k+m)-\mathcal H(k)}{mn}.
\]
Take $n\to\infty$ and then $\upsilon\downarrow0$. This proves the individual limits, uniformly on compact interior fractions by the subsequence criterion.

\section{Strict transition and ordering in mass}
For $\tau\ge\tau_c$ the unpenalized minimizer has zero penalty and unchanged level. Below the threshold $W_\tau$ must be active, since otherwise the first variation would identify $\mu_\tau$ with $\mu_q$.

\begin{lemma}
If $\sigma$ is a nonzero signed measure of bounded density on $[a,b]$ with zero mass, then $\max_{\supp\sigma^+}G\sigma>0$.
\end{lemma}
\begin{proof}
In the right half-plane extend the potential as
$V(z)=\int\log|(z+x)/(z-x)|\dd\sigma(x)$. It is continuous, vanishes on the boundary and at infinity, and is subharmonic off $\supp\sigma^+$. If nonpositive on the positive support, it is nonpositive everywhere by the maximum principle. But
\[
 \int_\R\log\left|\frac{r+iy+x}{r+iy-x}\right|\dd y
 =\pi(r+x-|r-x|)=2\pi\min(r,x).
\]
For $0<r<a$ integration against $\sigma$ gives zero by Fubini. Thus $V$ vanishes throughout this strip, then by harmonic continuation off the segment, and by continuity everywhere. This contradicts $-\Delta V=2\pi\sigma$.
\end{proof}

For $\sigma=\mu_\tau-\mu_q$ the positive support lies in the new occupied and old available supports. There $G\sigma\le\ell_\tau-\ell_0-W_\tau$. On the negative support the inequality reverses. Apply the lemma to both signs, or use a common support point when $\sigma=0$. Since $W_\tau$ decreases in $x$ when active,
\begin{equation}\label{sandwich}
 2W_\tau(b)\le S_\tau-S_C\le2W_\tau(a).
\end{equation}
The lower bound is then positive. In particular below threshold the ratio is $\exp[-n(S_\tau-S_C)+o(n)]$.

For $p<q$ interior put $\sigma=\mu_p-\mu_q$ and let $c$ be the unpenalized level at $p$ minus that at $q$, so $c\le0$. On $\supp\sigma^-$ we have $V\ge c$. Off it $V$ is superharmonic, so the same bound holds everywhere. On $\supp\sigma^+$ we have $V\le c$. Were this positive part nonzero, choose a Lebesgue point $x$ there with density $\sigma'(x)>0$. As $y\downarrow0$, $\partial_y V(x+iy)\to-\pi\sigma'(x)$ by the Poisson kernel, since the reflected term is $O(y)$. This contradicts the minimum at $x$. Hence $\mu_p\le\mu_q$. Integration against $2/x$ gives the stated bounds, extending by mass to $\mu_0=0,\mu_1=g\,dx$. For $0<\tau<\tau_c(1)$ the inverse $q_c=\tau_c^{-1}(\tau)$ separates the two regimes.

\section{Concentration and relative error}\label{concentration}
For $f(t)=\sum_{j\in P}c_j e^{-x_jt}$ nonzero and $0<\gamma<a$ we have
\begin{equation}\label{tail}
 \frac{\int_T^\infty|f|^2\dd t}{\int_0^\infty|f|^2\dd t}
 \le e^{-2\gamma T}\prod_{j\in P}\left(\frac{x_j+\gamma}{x_j-\gamma}\right)^2 .
\end{equation}
Indeed let $F(z)=\sum c_j/(z+x_j)$ and
$H(z)=\overline{F(-\bar z)}\prod_{j\in P}(z-x_j)/(z+x_j)$.
The right poles cancel and $H$ is strictly proper with simple left poles. Thus it is the Laplace transform of a sum of decaying exponentials. Its $L^2$ norm on $\Re z=\gamma$ is at most that on the imaginary axis by Plancherel, and $|H|=|F|$ on the axis. Bounding each inverse product factor on the shifted line by $(x_j+\gamma)/(x_j-\gamma)$ bounds the norm of $F(-\gamma+i\,\cdot)$, hence that of $e^{\gamma t}f$. This proves \eqref{tail}.

Under the law $\mathbb P_C(P)=\det C_P/Z_k(C)$, every fixed weak neighborhood $U$ of $\mu_q$ satisfies
$\mathbb P_C(\mu_P\notin U)\le e^{-\eta n^2}$ for some $\eta>0$ and large $n$. Indeed without a fixed energy gap outside an open subneighborhood there would be a sequence outside it with a weak limit minimizing $E$, by the truncated diagonal argument applied to \eqref{cauchy}. This contradicts uniqueness. The prefactors have uniform logarithm $o(n^2)$ and $2^n$ choices are absorbed by the gap.

The derivative at zero of the expression maximized in $\mathcal J_\tau$ is $2(\tau-\tau_c)$. For $0<c<\mathcal J_\tau$, fix $\gamma$ and $c'>c$ so that the expression exceeds $c'$ throughout a neighborhood of $\mu_q$, by continuity in the measure. On this event \eqref{tail} gives $(1-e^{-c'n})C_P\preceq \LT_P\preceq C_P$. Taking determinants and averaging yields
\begin{equation}\label{deficit}
 0\le d_k^*=1-Z_k(\LT)/Z_k(C)\le k e^{-c'n}+e^{-\eta n^2}=O(e^{-cn}).
\end{equation}

\section{Exterior powers and projectors}\label{exterior}
The rank-one displacement argument of \cite{relative,BT} is particularly short here. For $s=\sqrt{ab}$, $R_{ii}=(x_i-s)/(x_i+s)$ and $u_i=\sqrt{2s}d_i/(x_i+s)$, $C-RCR=uu^*$. Interlacing and the equality of spectra of $RCR$ and $C^{1/2}R^2C^{1/2}\preceq\|R\|^2C$ give
\[
 \lambda_{j+1}(C)\le\rho\lambda_j(C),\qquad
 \rho=\left(\frac{\sqrt b-\sqrt a}{\sqrt b+\sqrt a}\right)^2<1.
\]
For $1\le k<n$ let $\mc=\wedge^k C,\ml=\wedge^k \LT$ and $\lambda_{[k]}=\prod_{j\le k}\lambda_j(C)$. Factoring $\LT=C^{1/2}\mathcal R C^{1/2}$ with $0\prec\mathcal R\preceq I$ gives $\ml\preceq\mc$. Their traces are the minor sums. Writing $r_j=i_j-j$ in the sum over ordered spectral indices gives
\[
 \frac{Z_k(C)}{\lambda_{[k]}}\le\sum_{0\le r_1\le\cdots\le r_k}\rho^{\sum r_j}
 =\prod_{j=1}^k(1-\rho^j)^{-1}\le B_\rho:=\prod_{j\ge1}(1-\rho^j)^{-1}<\infty .
\]
The equality sums the nonnegative successive increments separately.
For $t=\tr(\mc-\ml)$ we have $0\preceq\mc-\ml\preceq tI$ and $t/\lambda_{[k]}\le B_\rho d_k^*=:\eps$. The leading eigenvalue of $\ml$ is at least $\lambda_{[k]}-t$. The product of the first $k$ eigenvalue ratios is thus at least $1-\eps$, and each ratio is at least as large.

Assume $\eps<1-\rho$. The second eigenvalues of both exterior powers are at most $\rho \lambda_{[k]}$. Let $u,v$ now denote their respective leading unit vectors in the order $\mc,\ml$. The shift $\ml+tI/2$ is within $t/2$ of $\mc$ and has top eigenvalue at least $\lambda_{[k]}-t/2$. Projecting its equation for $v$ onto $u^\perp$ and inverting there gives
\[
 \sin\angle(u,v)\le\frac{t/2}{(1-\rho)\lambda_{[k]}-t/2}
 \le\frac{\eps}{2(1-\rho)-\eps}.
\]
For the principal angles $\theta_i$ between the original subspaces, the squared determinant of the overlap matrix gives $|\langle u,v\rangle|^2=\prod_i\cos^2\theta_i$. Thus the operator distance is at most $\sin\angle(u,v)$, and the squared Hilbert--Schmidt distance is $2\sum_i\sin^2\theta_i\le-2\log|\langle u,v\rangle|^2$. Together with \eqref{deficit} this proves Theorem~\ref{main}. Subtracting consecutive projectors also gives exponential convergence of the individual unit eigenvectors up to sign.

\section{The cubic energy excess}
Fix $q$, write $\mu=\mu_q$, $\sigma=\mu_\tau-\mu$ and $\|\sigma\|_G^2=E(\sigma)$. The series in Section~\ref{level} gives
\begin{equation}\label{dual}
 \left|\int f\dd\sigma\right|\le C\|f\|_{C^1[a,b]}\|\sigma\|_G.
\end{equation}
Indeed with the Fourier convention $e^{-it\xi}$ the first term alone bounds $E(\sigma)$ below by \[4\int|\widehat{\sigma_{\log}}(\xi)|^2(1+\xi^2)^{-1}\dd\xi/(2\pi),\] where $\sigma_{\log}$ is the logarithmic pushforward. Extend $f(e^t)$ linearly to zero over adjacent intervals of length one. Its $H^1$ norm is bounded by a constant times $\|f\|_{C^1}$. Apply Plancherel and Cauchy--Schwarz.

For the original measure,
\[
 M_\mu(s)-\tau/2=\delta/2-m_3s^2/2+O(s^4).
\]
The positive part is supported on $s=O(\sqrt\delta)$ by monotonicity, so $\|W[\mu]\|_{C^1}=O(\delta^2)$. Write $D_0=U_0-\ell_0$. Minimality and convexity of the penalty imply
\[
 0\ge F_\tau-F_C-R_\tau(\mu)
 \ge E(\sigma)+2\int D_0\dd\sigma+2\int W[\mu]\dd\sigma.
\]
The middle integral is nonnegative. By \eqref{dual}, $\|\sigma\|_G=O(\delta^2)$, $\int D_0\dd\sigma=O(\delta^4)$ and reoptimization saves at most $O(\delta^4)$. With $u=s^2$ we get
\[
 F_\tau-F_C=\tfrac18\int_0^{\delta/m_3}(\delta-m_3u)^2\dd u+O(\delta^4)
 =\frac{\delta^3}{24m_3}+O(\delta^4).
\]
Indeed the two positive parts differ by $O(\delta^2)$ on a union of length $O(\delta)$ in $u$, and each is $O(\delta)$. By \eqref{dual} each fixed inverse moment changes by $O(\delta^2)$. The new active radius therefore satisfies $A^2=\delta/m_3+O(\delta^2)$. The same substitution in the linear integral, replacing $(x^2+u)^{-1/2}$ by $1/x+O(u)$ in $C^1$, gives
\begin{equation}\label{field}
 W_\tau(x)=\frac{\delta^2}{8m_3x}+O_{C^1}(\delta^3).
\end{equation}
Substitution in \eqref{sandwich} proves both explicit bounds in Theorem~\ref{critical}. We do not differentiate the energy remainder in mass.

\section{The coefficient at a single regular mass}
Assume the interval hypothesis of Theorem~\ref{critical}. For every positive nondegenerate interval $I=[l,r]$ let
\[
 d\om_I(x)=\frac{c_I\dd x}{\sqrt{(x^2-l^2)(r^2-x^2)}},\qquad \om_I(I)=1 .
\]
For the free interval at mass $q$, this is $\widehat\omega_q$ in physical coordinates, the pushforward of $\omega_q$ in \cite[(1.1)]{Cauchy}. Indeed the derivative of its potential in the interior reduces, by $u=y^2$, to the principal value of the arcsine integral with denominator $u-x^2$. It vanishes by $u=l^2+(r^2-l^2)\sin^2 t$ followed by $v=\tan t$, which reduces it to a multiple of $\mathrm{pv}\int_0^\infty (v^2-d^2)^{-1}\dd v$ for some $d>0$. Differentiation in principal value follows by subtracting the local density at $x$ in a symmetric neighborhood. The potential is continuous through the endpoints by the $L^{3/2}$ density and local $L^3$ integrability of the logarithm. Write $e_I$ for its constant value on $I$. Expanding the energy about $\om_I$ proves minimality and uniqueness among probabilities on $I$ of finite energy, by the kernel series.

\subsection*{Two endpoint estimates}
Let $D_\tau=U_\tau-\ell_\tau$, $\Delta\ell=\ell_\tau-\ell_0$. The signed products $D_0\dd\sigma$ and $-D_\tau\dd\sigma$ are nonnegative measures and
\[
 \int(D_0-D_\tau)\dd\sigma=-E(\sigma)-\int W_\tau\dd\sigma=O(\delta^4)
\]
by \eqref{dual} and \eqref{field}. Where $D_\tau>0$ the new density is zero and where $D_\tau<0$ it is $g$. Thus
\[
 \int_I|D_\tau|\min(\mu',g-\mu')\dd x=O(\delta^4).
\]
On $J_w=[l+w,r-w]$ this yields $\int_{J_w}|D_\tau|\dd x=O_w(\delta^4)$. On the endpoint strips $E_w=I\setminus J_w$ use $D_\tau=G\sigma+W_\tau-\Delta\ell$ and \eqref{sandwich}. Since $\om_I$ has bounded density on $J_w$,
\[
 \delta^{-2}\left|\int_I D_\tau\dd\om_I\right|
 \le C_w\delta^2+C\|\om_I|_{E_w}\|_G+C\om_I(E_w).
\]
Take the upper limit as $\delta\downarrow0$ at fixed $w$, then $w\downarrow0$. The restricted energy vanishes by finite energy and absence of atoms. Thus the integral is $o(\delta^2)$.

For $I_\alpha=[l-\alpha,r+\alpha]\subset(a,b)$ we have $\inf_{[a,b]\setminus I_\alpha}|D_0|>0$ by continuity and strict separation from zero. On $\{D_0<0\}$ the original density is $g$, and on $\{D_0>0\}$ it is zero. Hence $D_0\dd\sigma=|D_0|\dd|\sigma|$ in either case. It follows that $|\sigma|([a,b]\setminus I_\alpha)=O_\alpha(\delta^4)$ by the bound on $\int D_0\dd\sigma$. Since $\sigma$ has mass zero,
\[
 \int G\sigma\dd\om_{I_\alpha}=
 \int_{[a,b]\setminus I_\alpha}(G\om_{I_\alpha}-e_{I_\alpha})\dd\sigma=O_\alpha(\delta^4).
\]
The mutual energy of the two probabilities is $e_{I_\alpha}$, so
$\|\om_I-\om_{I_\alpha}\|_G^2=e_I-e_{I_\alpha}\to0$ by weak compactness and lower semicontinuity on decreasing intervals. Consequently
\[
 \delta^{-2}\left|\int G\sigma\dd\om_I\right|
 \le C_\alpha\delta^2+C\sqrt{e_I-e_{I_\alpha}}.
\]
Let $\delta\downarrow0$ before $\alpha\downarrow0$. Averaging the identity for $D_\tau$ over $I$ now gives
\begin{equation}\label{exact}
 S_\tau-S_C=2\Delta\ell=\frac{\delta^2}{4m_3}\int x^{-1}\dd\om_I+o(\delta^2).
\end{equation}

\subsection*{The mass derivative}
For either sign of $\upsilon$ the measure $\zeta_\upsilon=(\mu_{q+\upsilon}-\mu_q)/\upsilon$ is a probability by ordering. Take a bounded probability density $p$ compactly supported in $(l,r)$. The competitor $\mu_q+\upsilon p\,dx$ is admissible for small $|\upsilon|$. Subtracting the common linear term $2\upsilon\ell_0$ gives
\[
 0\le 2\int D_0\dd(\mu_{q+\upsilon}-\mu_q),\qquad
 2\int D_0\dd(\mu_{q+\upsilon}-\mu_q)+\upsilon^2E(\zeta_\upsilon)\le \upsilon^2 E(p\,dx).
\]
Off $I_\alpha$ the integrand measure in the first integral equals $|D_0|\,|\upsilon|\,d\zeta_\upsilon$. Hence the mass there is $O_\alpha(|\upsilon|)$. Every weak limit is supported on $I$. Taking $p\,dx$ to be normalized restrictions of $\om_I$ to increasing interior intervals gives $\limsup E(\zeta_\upsilon)\le e_I$. Lower semicontinuity and uniqueness identify every limit with $\om_I$. Therefore $\tau_c'(q)=2\int x^{-1}\dd\om_I$. Substitution into \eqref{exact} proves Theorem~\ref{critical} without assuming regularity at neighboring masses.

\section{A Tracy--Widom limit for sums of minors}\label{tw}
In this section we allow any distinct nodes in $[a,b]$, $a>0$, and arbitrary $d_i>0$. Put $X=\operatorname{diag}(x_i)$ and write $\LT(T)$ to display the time dependence. Recall that $\Pi_k(C)$ is the leading spectral projector. Use $F_{\mathrm{TW},2}(s)=\det(1-K_{\rm Ai})_{L^2(s,\infty)}$, where
$K_{\rm Ai}(u,v)=\int_0^\infty\Ai(u+r)\Ai(v+r)\dd r$.

For a fixed principal minor the time cutoff gives a classical last-passage probability. Johansson \cite{Joh} established the Tracy--Widom limit for homogeneous exponential weights. The continuous Schur formula of Borodin and P\'ech\'e \cite[Section 2]{BP} allows different row and column parameters. Here both lists are the same selected nodes. In the homogeneous complex white Wishart setting, El Karoui \cite{EK} obtained a rate of order $k^{-2/3}$ with suitable centering and scaling. Emrah \cite[Sections 1.3 and 4.2]{Emrah} studied inhomogeneous growth, treating fluctuations for geometric weights under ergodic assumptions.

The conditional center $t_I$ below is the symmetric specialization of the variational formula of Emrah, Janjigian and Sepp\"al\"ainen \cite[Section 3.1]{EJS}. For a different class of heterogeneous Gram matrices, Ding and Yang \cite[Theorem III.2]{DY} prove a type-1 Tracy--Widom limit under their real-entry hypotheses. Our problem requires an error estimate uniform in the entire list, since the two sets of rates are drawn together and may contain arbitrarily close pairs.

The sum over minors selects the rates by a fixed-size determinantal process \cite{KT}. Petrov \cite[Proposition 1 and (5)]{Petrov} gives a related Cauchy $L$-ensemble on positive integers with variable cardinality. We use the Cauchy spectral gap and a rank-one displacement identity to control the random shift and scale. This argument builds on the analysis of linear statistics in \cite{counts,strong,relative}. Proposition~\ref{uniform} gives the conditional estimate used in Theorem~\ref{finite}. Corollary~\ref{mean} identifies the leading centering error. Two examples separate the effects of using the leading spectral projector and of replacing finite-dimensional data by their continuum limits.

\subsection{The last-passage representation}
Let $I=\{i_1<\cdots<i_k\}$ and $r_p=x_{i_p}$. Conditional on $I$, let $W_{pq}$, $1\le p,q\le k$, be independent exponential random variables of rates $r_p+r_q$. The two sites $(p,q)$ and $(q,p)$ are independent when $p\ne q$. Write $G_I$ for the maximum sum of the site weights along an up-right path from $(1,1)$ to $(k,k)$, including both endpoints. Put
\[
 \mathbb P_C(I)=\frac{\det C_I}{Z_k(C)},\qquad R_k(T)=\frac{Z_k(\LT(T))}{Z_k(C)}.
\]
For $T\ge0$ we have
\begin{equation}\label{lpp}
 \frac{\det \LT_I(T)}{\det C_I}=\mathbb P(G_I\le T\mid I),\qquad
 R_k(T)=\sum_{|I|=k}\mathbb P_C(I)\,\mathbb P(G_I\le T\mid I).
\end{equation}

\begin{proof}
We recall the Schur argument of \cite[Section 2, (9)--(11)]{BP}, keeping the normalization explicit. With mesh $v>0$ take independent geometric weights on $\{0,1,\ldots\}$ with mass $(1-a_pa_q)(a_pa_q)^m$ at $m$, $a_p=e^{-vr_p}$. After multiplication by $v$ these weights converge jointly to the exponential weights above. The maximum over finitely many path sums is continuous and its limiting distribution has no atoms. By the Robinson--Schensted--Knuth correspondence the distribution of the geometric last-passage time at integer cutoff $N$ is the ratio of the sums of $s_\lambda(a)^2$ over partitions of length at most $k$ with and without $\lambda_1\le N$.

The alternant formula with $m_j=\lambda_j+k-j$ cancels the common denominator. The numerator is a sum of $\det[e^{-r_p v m_j}]^2$ over $N+k-1\ge m_1>\cdots>m_k\ge0$. Taking $N=\lfloor T/v\rfloor$ and multiplying both sums by $v^k$ yields the ratio $J(T)/J(\infty)$, where
\[
 J(T)=\frac1{k!}\int_{[0,T]^k}\left(\det[e^{-r_p u_j}]_{p,j=1}^k\right)^2\,d^ku.
\]
Indeed the integrand is symmetric, vanishes at collisions and is bounded by $(k!)^2e^{-2a\sum_j u_j}$, which also controls the unbounded Riemann sums. This limit is taken for fixed $k$. Andr\'eief's identity gives
$J(T)=\det[\int_0^T e^{-(r_p+r_q)u}\dd u]_{p,q=1}^k$.
The amplitudes cancel from the ratio of the two principal determinants. Summation gives the second identity in \eqref{lpp}.
\end{proof}

\begin{theorem}\label{finite}
Fix $0<a<b$ and $S<\infty$. Let $k\to\infty$ with $k\le n$.
All estimates below hold uniformly for $|s|\le S$, all distinct nodes in $[a,b]$ and all positive amplitudes.

Set
\[
 t_k=2\tr(\Pi_k(C)X^{-1}),\qquad h_k=(2\tr(\Pi_k(C)X^{-3}))^{1/3}.
\]
Then
\[
 \frac{Z_k(\LT(t_k+h_ks))}{Z_k(C)}=F_{\mathrm{TW},2}(s)+O_{a,b,S}(k^{-1/3}).
\]
No lower bound on the node spacing is required.
\end{theorem}

\subsection{Conditional estimate and proof of Theorem~\ref{finite}}
For symmetric exponential last-passage percolation we need a rate uniform over the entire parameter list. We did not find this estimate in the following form. By symmetry of the parameter lists the saddle point is at the origin, which makes the uniform estimate elementary.

\begin{proposition}[Uniform conditional estimate]\label{uniform}
Under the assumptions of Theorem~\ref{finite}, fix a $k$-element set $I$ and put
$t_I=2\sum_{i\in I}x_i^{-1}$ and $h_I=(2\sum_{i\in I}x_i^{-3})^{1/3}$. Then, uniformly over these sets, the nodes and $|s|\le S$,
\[
 \mathbb P(G_I\le t_I+h_Is\mid I)=F_{\mathrm{TW},2}(s)+O_{a,b,S}(k^{-2/3}).
\]
\end{proposition}
\begin{proof}

\textbf{Conditional determinant.}
For equal row and column lists the objective in \cite[(3.2)--(3.3)]{EJS} is
\[
 \sum_{i\in I}\left(\frac{1}{x_i+z}+\frac{1}{x_i-z}\right),\qquad |z|<\min_{i\in I}x_i.
\]
It is even and strictly convex, with minimum $t_I$ at zero. Both centers $t_I,t_k$ lie in $[2k/b,2k/a]$, and both cubed scales lie in $[2k/b^3,2k/a^3]$. Thus all the evaluation times are positive for large $k$.
For fixed $I$ let $A_{ij}=1/(x_i+x_j)$ on $I$.
The ratio $\det \LT_I(T)/\det C_I$ equals $\det(1-K_I)_{L^2(T,\infty)}$ where
\[K_I(t,u)=\sum_{i,j\in I}e^{-x_it}(A^{-1})_{ij}e^{-x_ju}.\]
Indeed the weights cancel and the claim follows by exchanging the factors in the finite-rank determinant for the omitted Gram integral. Define
\[
 \mathfrak b(z)=\prod_{i\in I}\frac{z-x_i}{z+x_i},\quad
 \mathfrak b(z)-1=\sum_{i\in I}\frac{c_i}{z+x_i},\qquad
 \mathcal U(t)=\sum_{i\in I}c_i e^{-x_it},\quad t>0.
\]
Then $A^{-1}_{ij}=c_ic_j/(x_i+x_j)$. To see this, $Ac=-\mathbf1$ by evaluation at $x_j$, and $\mathfrak b'(x_j)=-1/c_j$ by $\mathfrak b(z)\mathfrak b(-z)=1$. Subtraction and differentiation of the partial fractions give the off-diagonal and diagonal entries of $A\operatorname{diag}(c)A$, respectively. Thus
\[
 K_I(t,u)=\int_0^\infty \mathcal U(t+r)\mathcal U(u+r)\dd r .
\]
This factorization avoids any uniform bound on the individual residues.

\textbf{Uniform Airy approximation.}
Write $h=h_I$, $t_0=t_I$, $\gamma=1/h<a/2$ for large $k$. Extend $\mathcal U$ by zero at negative arguments and set
$f(u)=(-1)^k h \mathcal U(t_0+hu)$. We claim
\begin{equation}\label{l2}
 \|e^u(f(u)-\Ai(u))\|_{L^2(\R)}=O(h^{-2}).
\end{equation}
With Fourier convention $e^{-i\xi u}$ the transform of $e^uf$ is
\[
 (-1)^ke^{t_0z}(\mathfrak b(z)-1),\qquad z=(-1+i\xi)/h .
\]
The transform of $e^u\Ai(u)$ is $\exp((1-i\xi)^3/3)$ by the vertical Airy integral. On $|\xi|\le h^{1/4}$ the convergent logarithm series gives
\[
 e^{t_0z}(-1)^k \mathfrak b(z)=
 \exp\left(-h^3z^3/3+O(h^{-2}(1+|\xi|)^5)\right).
\]
Here $k\asymp h^3$ and the linear terms cancel. The remainder in the exponent is uniformly small and the leading modulus is $e^{1/3-\xi^2}$. Hence the $L^2$ error on this interval is $O(h^{-2})$, including the subtracted constant times $e^{-t_0/h}$.

For the remaining frequencies put $y=\xi/h$. Each summand of $\log|\mathfrak b(-\gamma+iy)|$ is
\[
 b_x(y)=\tfrac12\log\frac{(x+\gamma)^2+y^2}{(x-\gamma)^2+y^2}.
\]
We have $b_x(0)=2\gamma/x+O(\gamma^3)$ and
\[
 b_x(0)-b_x(y)=\int_0^{y^2}
 \frac{2x\gamma\dd v}{((x+\gamma)^2+v)((x-\gamma)^2+v)}
 \ge c\gamma\min(y^2,1).
\]
Thus $|e^{t_0z}\mathfrak b(z)|\le C\exp(-c\min(\xi^2,h^2))$.
For $h^{1/4}<|\xi|\le h$ this and the constant term suffice.
For $|\xi|>h$ one must retain the subtraction. Each factor has modulus at least one, so telescoping gives
$|\mathfrak b(z)-1|\le |\mathfrak b(z)|\,2bk/|y|$.
The resulting squared integral is $O(k^2h e^{-c h^2})$. Plancherel proves \eqref{l2}.

For threshold $T=t_0+hs$ the rescaled kernel is $D_fD_f^*$, where $D_f:L^2(0,\infty)\to L^2(s,\infty)$ has kernel $f(u+r)$. The sign cancels. We have
\[
 \|D_f-D_{\Ai}\|_{\HS}^2=\int_s^\infty(v-s)|f(v)-\Ai(v)|^2\dd v=O_s(h^{-4}).
\]
Here $\sup_{v\ge s}(v-s)e^{-2v}=e^{-2s}/(2e)$, uniformly bounded for $|s|\le S$. The Airy factor has bounded Hilbert--Schmidt norm on compact ranges of $s$ by its weighted $L^2$ bound. The product difference is therefore $O_s(h^{-2})$ in trace norm. By continuity of Fredholm determinants with the trace norm bound
$|\det(1-U)-\det(1-V)|\le\|U-V\|_1\exp(1+\|U\|_1+\|V\|_1)$, we obtain
\begin{equation}\label{cond}
 \det \LT_I(t_I+h_Is)/\det C_I=F_{\mathrm{TW},2}(s)+O_{a,b,S}(k^{-2/3}).
\end{equation}
The same argument on a fixed half-line with translated Airy factors shows local Lipschitz continuity of $F_{\mathrm{TW},2}$ since $e^u\Ai'(u)\in L^2$ by the same transform.

\end{proof}

\begin{proof}[Proof of Theorem~\ref{finite}]
The moment estimate \eqref{con} follows from \cite[Lemma 5.1]{counts} and the gap in \cite{relative} by conditioning the determinantal process with kernel $zC(I+zC)^{-1}$ on its count. We first give a direct proof.
\textbf{Averaging over principal minors.}
Let $\lambda_j,v_j$ be the decreasing eigenvalues and orthonormal eigenvectors of $C$. Recall $\rho=((\sqrt b-\sqrt a)/(\sqrt b+\sqrt a))^2$. The displacement argument in Section~\ref{exterior} gives $\lambda_{j+1}\le\rho\lambda_j$ without assumptions on spacing or amplitudes.

By Cauchy--Binet, in the standard projection mixture for a $k$-DPP \cite[Lemmas 1--2 and Section 3]{KT}, the law of $I$ is obtained by choosing spectral indices $J=\{j_1<\cdots<j_k\}$ with weights proportional to $\prod_{j\in J}\lambda_j$, then choosing $I$ with probability $\det (P_J)_{I,I}$, $P_J=\sum_{j\in J}v_jv_j^*$. The displacement identity
$X^{-1}C+CX^{-1}=(X^{-1}\mathbf d)(X^{-1}\mathbf d)^*$ gives, with $\mathbf d=(d_i)_i$ and $Y=X^{-1}$,
\[
 |v_i^*Yv_j|=\frac{2\sqrt{\lambda_i\lambda_j}}{\lambda_i+\lambda_j}
 \sqrt{(v_i^*Yv_i)(v_j^*Yv_j)}
 \le 2a^{-1}\rho^{|i-j|/2}.
\]
In particular $\|[\Pi_k(C),Y]\|_{\HS}^2\le8a^{-2}\sum_{r\ge1}r\rho^r$.
The commutator product rule gives the same boundedness for $Y^3$.

For $D=Y$ or $Y^3$, let $A_D(I)=\sum_{i\in I}D_{ii}$. Conditional on $J$ its mean is $\tr(P_JD)$ and its variance is $\|[P_J,D]\|_{\HS}^2/2$. Indeed its exponential moment is $\det(V_J^*e^{zD}V_J)$ by Cauchy--Binet, with $V_J$ the selected eigenvector matrix. Differentiate the logarithm twice at zero.
For $m=\sum_{\alpha=1}^k(j_\alpha-\alpha)$ we have $\|P_J-\Pi_k(C)\|_1\le2m$ and $\|P_J-\Pi_k(C)\|_{\HS}^2\le2m$. Moreover for $1<r<1/\rho$,
\[
 \E r^m\le\sum_{0\le u_1\le\cdots\le u_k}(r\rho)^{\sum u_j}
 \le\prod_{i=1}^\infty(1-(r\rho)^i)^{-1}.
\]
Here the denominator was bounded below by the first $k$ eigenvalue product. Consequently the conditional variance is $O(1+m)$ and the conditional mean differs from $\tr(\Pi_k(C)D)$ by $O(m)$. Thus
\begin{equation}\label{con}
 \E|t_I-t_k|^2+\E|h_I^3-h_k^3|^2=O_{a,b}(1).
\end{equation}
\textbf{Connection with earlier variance bounds.} Set $z=1/\lambda_k(C)$. On \emph{all} subsets of $\{0,\ldots,n-1\}$ define a random set $U$ by
\[
 \mathbb P_z(U=A)=\frac{z^{|A|}\det C_A}{\det(I_n+zC)},\qquad \det C_\varnothing=1.
\]
Conditional on $N=|U|=k$, this gives exactly the law $\mathbb P_C$ of the selected nodes in \eqref{lpp}. Expanding the determinant in principal minors gives the count generating function
\[
 \mathbb E_z w^N=\frac{\det(I_n+wzC)}{\det(I_n+zC)}
 =\prod_{j=1}^n(1-p_j+wp_j),\qquad p_j=\frac{z\lambda_j}{1+z\lambda_j}.
\] The geometric gap implies
\[
 \sum_j|p_j-\mathbf1_{\{j\le k\}}|\le\frac{1+\rho}{1-\rho},\qquad
 \mathbb P_z(N=k)\ge\prod_{j\le k}p_j\prod_{j>k}(1-p_j)
 \ge\frac1{2\prod_{m\ge1}(1+\rho^m)^2}.
\]
Thus the count variance is bounded. The cited lemma bounds the variances of both statistics since $x^{-1}$ and $x^{-3}$ are Lipschitz functions of $x^2$ on $[a,b]$. The first inequality bounds the difference between the means under $\mathbb P_z$ and the projector traces by a constant times $\|D\|$. Conditioning the second moments about those traces now gives \eqref{con}. See also \cite[Section 4]{strong} for related conditioning in the regular setting.

\textbf{Transfer to the mixture.}
Both scales are comparable to $k^{1/3}$. Factoring the difference of cubes gives
\[
 |h_I/h_k-1|\le C_{a,b}k^{-1}|h_I^3-h_k^3|.
\] At $T=t_k+h_ks$, the variable $s_I=(T-t_I)/h_I$ satisfies $\E|s_I-s|^2=O_s(k^{-2/3})$. On $|s_I-s|\le1$ use \eqref{cond} and local Lipschitz continuity. On its complement use the probability bound and the fact that determinant ratios lie in $[0,1]$. Averaging proves Theorem~\ref{finite}.
\end{proof}

\subsection{Mean centering and sharpness}
Write $\pi_i=\mathbb P_C(i\in I)$ and set
\[
 \bar t_k=\E_C t_I=2\sum_{i=0}^{n-1}\frac{\pi_i}{x_i}
 =2\left.\frac{d}{dz}\log Z_k(e^{zY/2}Ce^{zY/2})\right|_{z=0}.
\]
The last equality follows by differentiating the finite minor sum. This is the mean of the conditional centers, not the mean passage time.

\begin{corollary}\label{mean}
Uniformly for fixed $S,M_0$, $|s|\le S$ and $|t-t_k|\le M_0$,
\begin{equation}\label{corr}
 R_k(t+h_ks)=F_{\mathrm{TW},2}(s)+\frac{t-\bar t_k}{h_k}F_{\mathrm{TW},2}'(s)+O_{a,b,S,M_0}(k^{-2/3}).
\end{equation}
In particular, $R_k(\bar t_k+h_ks)=F_{\mathrm{TW},2}(s)+O_{a,b,S}(k^{-2/3})$.
\end{corollary}
\begin{proof}
Equation \eqref{con} gives $|\bar t_k-t_k|=O_{a,b}(1)$. The translated Airy factor is twice continuously differentiable in Hilbert--Schmidt norm, since $e^u\Ai^{(j)}(u)\in L^2$ for $j=1,2$ by the Fourier calculation above. Thus its product with its adjoint is twice continuously differentiable in trace norm, and $F_{\mathrm{TW},2}$ is locally $C^2$ by analyticity of the Fredholm determinant in the operator.

Put $w_I=(t+h_ks-t_I)/h_I-s$. Then $\E_C w_I^2=O(k^{-2/3})$ by \eqref{con}. For $|w_I|\le1$ apply \eqref{cond} and Taylor expansion at $s$. Otherwise the error of the conditional probability relative to $F_{\mathrm{TW},2}(s)+w_I F_{\mathrm{TW},2}'(s)$ is at most $C_S w_I^2$. Finally,
\[
 \E_C w_I=\frac{t-\bar t_k}{h_k}
 +\E_C[(t-t_I)(h_I^{-1}-h_k^{-1})]+s\,\E_C(h_k/h_I-1).
\]
The last two terms are $O(k^{-4/3})$ and $O(k^{-1})$, respectively, by \eqref{con}, Cauchy--Schwarz and the derivative bounds for $u^{-1/3}$ on $u\asymp k$. Averaging proves \eqref{corr}.
\end{proof}

\begin{remark}[Sharpness for the projector center]
For some sequences of nodes and amplitudes in the class of Theorem~\ref{finite} and some fixed $s$, the absolute error at $t_k+h_ks$ is $\Theta(k^{-1/3})$. This assertion concerns unrestricted amplitudes only.
Take $n=k+1$, with $k-1$ distinct nodes $w$ in $[5/4,7/4]$ of amplitude $M$, and two further nodes $x=1,2$ of amplitudes $2\prod_w|(x+w)/(x-w)|$. First let $M\to\infty$ for fixed $k$. In block form the matrix and its Schur complement are
\[
 C_M=\begin{pmatrix}M^2 A&M B\\MB^*&D\end{pmatrix},\qquad
 S_*=D-B^*A^{-1}B\ \sim\
 \begin{pmatrix}2&4/3\\4/3&1\end{pmatrix},
\]
where $\sim$ denotes conjugation by a diagonal sign matrix. Indeed eliminating a node $w$ multiplies the remaining Cauchy kernel by $(x-w)(y-w)/((x+w)(y+w))$, by direct subtraction. Only the two minors containing every $w$ contribute at order $M^{2(k-1)}$. Their leading coefficients are $\det A$ times the diagonal entries of $S_*$. Thus the inclusion probability of node 1 tends to $2/3$.

Block inversion gives $C_M^{-1}\to0\oplus S_*^{-1}$. The top $k$ projector of $C_M$ tends to the identity on the first block and the top projector of $S_*$ on the second. Its limiting entry at node 1 is $p=(1+3/\sqrt{73})/2$. Hence $t_k-\bar t_k\to p-2/3>0$. Choose a finite $M=M(k)$ making the error at most $1/k$ for each $k$. At any fixed $s$ with $F_{\mathrm{TW},2}'(s)>0$ (such a point exists since $F_{\mathrm{TW},2}$ is a nonconstant continuously differentiable distribution function), \eqref{corr} gives an error of order $k^{-1/3}$ at $t=t_k$. This proves sharpness over the unrestricted class in Theorem~\ref{finite}.

\end{remark}
\subsection{Continuum centering}
Use the positive bi-Lipschitz midpoint grid of Section 1, $k/n\to q\in(0,1)$ and $\max|\log d_i|=o(n)$. Let $\mu_q$ minimize the energy $E(\mu)=\iint\log((x+y)/|x-y|)\dd\mu(x)\dd\mu(y)$ under the grid cap and mass $q$. Put $\tau_c=2\mu_q(x^{-1})$ and $m_3=\mu_q(x^{-3})$, with $\mu(f)=\int f\dd\mu$. The concentration argument of Section~\ref{concentration} and \eqref{con} imply $t_k/n\to\tau_c$ and $h_k^3/n\to2m_3$. If also $t_k-n\tau_c=o(n^{1/3})$, substituting $T=n\tau_c+(2nm_3)^{1/3}s$ in Theorem~\ref{finite} gives $F_{\mathrm{TW},2}(s)+o(1)$. A rate requires additional information.

\paragraph{Conditional consequence of the Cauchy expansion.}
The quantitative conclusion below assumes Lemmas 3.1, 4.3 and 8.3 of \cite{Cauchy}.
Assume the hypotheses of \cite{Cauchy} (G), (F), (W) with $\varphi(0)>0$ and $k=nq+O(1)$. Let $\log\chi$ be analytic near the free interval in grid coordinates and take
\[
 t_i^{\rm grid}=(i+1/2)/n,\qquad d_i=\sqrt{\varphi'(t_i^{\rm grid})/n}\,\chi(t_i^{\rm grid}).
\]
In the notation of \cite{Cauchy}, $t_i^{\rm grid}$ is $t_i$, $C=\Lambda_\chi B_n\Lambda_\chi$, $K_*=2G$ and $\mu_q=\varphi_\#(\rho_q\,dt)$. In particular, the pair energy there counts each interaction twice relative to $E$ here.
For $\ell=n-k$ the parameter $s_\ell=n-\ell/(1-q)$ in \cite[(8.4)]{Cauchy} is bounded. For either fixed sign $z=\pm1$ and $f(x)=1/x$,
\[
 \log\E\exp(z A_Y)=z\sum_{i=0}^{n-1} f(x_i)
 +\log\frac{D_{n,n-k}(\psi-zf)}{D_{n,n-k}(\psi)}
 =zn\mu_q(f)+O(1).
\]
Here $\psi=-2\log(\chi\circ\varphi^{-1})$ in the hole coordinates of \cite{Cauchy}. Indeed tilting the selected weights by $e^{zf/2}$ tilts the holes by $e^{-zf}$, and the common correction in \cite[Lemma 4.3]{Cauchy} cancels when both sums are localized to the same interval. Applying \cite[(8.4)]{Cauchy} to the resulting ratio of continuous integrals gives the leading difference $-z(n-k)\mu_{\rm hole}(f)$ with $\mu_{\rm hole}=(\varphi_\#dt-\mu_q)/(1-q)$ a probability. The midpoint sum has bounded error. Hence $\E|A_Y-n\mu_q(f)|^2=O(1)$ by $v^2\le e^v+e^{-v}$ and the two exponential moments, so \eqref{con} gives $t_k=n\tau_c+O(1)$. The same argument for $f(x)=x^{-3}$ gives $h_k^3=2nm_3+O(1)$. This yields
\[
 \boxed{\displaystyle
 \frac{Z_k(\LT(n\tau_c+(2nm_3)^{1/3}s))}{Z_k(C)}
 =F_{\mathrm{TW},2}(s)+O_s(n^{-1/3}).}
\]
This deduction uses the partition function expansion in \cite{Cauchy} directly.

\begin{remark}[Failure of unrestricted continuum centering]
On the uniform grid $[1,2]$ let $q=1/2$, $k=\lfloor n/2\rfloor$, $f=1/x$, $\nu_n=n^{-1/4}$ and $d_i=\exp(n\nu_n f(x_i)/2)$. These satisfy the subexponential condition. Choose a bounded smooth signed density $p$ of zero mass supported strictly inside the free interval, with $\beta_0=\int fp>0$ (two translated bumps). The explicit free density in Section~\ref{example} has strict slack there in both directions. For fixed small $c>0$ the measure $\mu_q+c\nu_n p\,dx$ is feasible and has energy $E(\mu_q)+c^2\nu_n^2 E(p\,dx)$ since the linear term vanishes. Its tilted objective $-E+\nu_n\mu(f)$ improves by $\kappa\nu_n^2$ where $\kappa=c\beta_0-c^2 E(p\,dx)>0$.

To quantify discretization, smear each chosen node uniformly over its cell with mass $1/n$. The logarithm of the unnormalized weight divided by $n^2$ equals the tilted objective of this measure up to $O(\log n/n)$ uniformly by summing $O(1/r)$ for pairs of cells $r\ge2$ apart and bounding diagonal and neighbor terms directly. Conversely cumulative rounding of the trial measure gives a smeared measure with cumulative discrepancy $O(1/n)$. Its energy error is $O(\log n/n)$. Truncate the singular logarithm at distance $1/n$, paying $O(1/n)$ against bounded densities, then integrate by parts against the discrepancy in each variable, using variation $O(\log n)$. Rounding the mass down costs $O(1/n)$ in the minimum energy by adding the missing mass at bounded density and using bounded potentials.

Thus all configurations with $A_Y/n\le\mu_q(f)+\kappa\nu_n/2$ lose at least $\kappa\nu_n^2/3$ on the normalized log scale for large $n$. Their total probability is at most $2^n e^{-\kappa n^2\nu_n^2/3}$. By \eqref{con}, $t_k-n\tau_c\ge c_1n^{3/4}$ for some $c_1>0$. At the continuum threshold plus any fixed multiple of $n^{1/3}$ the ratio therefore tends to zero, by monotonicity and Theorem~\ref{finite} at arbitrarily negative fixed arguments.

\end{remark}
\subsection{The uniform relative form bound}\label{global}
Return to the grid of Section 1. For $\tau>\tau_c(1)$ apply \eqref{tail} to all nodes. A small fixed $\gamma>0$ gives exponential decay of $\eta_n$ since the normalized log bound has limiting derivative $-2(\tau-\tau_c(1))$ at zero. For $\tau<\tau_c(1)$ choose an interior fraction with $\tau<\tau_c(q)$. The inequality $\LT\succeq(1-\eta_n)C$ and Theorem~\ref{main} imply $1-\eta_n\le\lambda_k(\LT)/\lambda_k(C)\to0$.

At equality take the full set $I$ in the conditional determinant argument. The norm of $K_I$ on $L^2(T,\infty)$ equals $\eta_n(T)$, since the nonzero eigenvalues equal those of $C^{-1/2}(C-\LT)C^{-1/2}$ by exchanging the two Gram factors. The midpoint rule for the Lipschitz function $1/\varphi$ gives $t_I=n\tau_c(1)+O(1)$. Thus $(T-t_I)/h_I\to0$. The trace norm estimate following \eqref{l2}, with the translated Airy factors, gives
\[
 \eta_n(n\tau_c(1))\longrightarrow
 \|K_{\rm Ai}\|_{L^2(0,\infty)\to L^2(0,\infty)}>0.
\]
Positivity follows from the nonzero Airy factor. This establishes the criterion for a vanishing relative form error.

\subsection{Comparison of the two tail exponents}
For fixed $q$, put $s=n^{2/3}(\tau-\tau_c)/(2m_3)^{1/3}$. The logarithmic tails of $F_{\mathrm{TW},2}$ have leading terms $-|s|^3/12$ on the left and $-4s^{3/2}/3$ for the log survival probability on the right \cite{left,right}. The first matches $-n^2\delta^3/(24m_3)$ in Theorem~\ref{critical}. For $u=\tau-\tau_c>0$ small the expression optimized in $\mathcal J_\tau$ is
$2u\gamma-(4/3)m_3\gamma^3+O(\gamma^5)$. Strict concavity and the derivative expansion give the maximizer $\gamma=\sqrt{u/(2m_3)}+O(u^{3/2})$. Hence
\[
 \mathcal J_\tau=\frac{4u^{3/2}}{3\sqrt{2m_3}}+O(u^{5/2}).
\]
The leading term of $-n\mathcal J_\tau$ matches the right tail. For related comparisons see Majumdar and Schehr \cite[Section 2.3]{MS} and the inhomogeneous growth expansion in \cite[(8.4)]{EJ}. This compares coefficients only. It neither exchanges limits nor establishes optimality of the upper bound in \eqref{deficit}.

\section{The uniform grid and numerical comparisons}\label{example}
For the uniform grid on $[1,2]$ put $P(x)=(x^2-1)(4-x^2)$. For $0<H<3/2$ and $1<x<2$ the density is
\[
 \frac{2}{\pi}\arcsin\min\left(1,\frac{H}{\sqrt{P(x)}}\right)
 =\int_0^H\frac{2\mathbf1_{\{t^2<P(x)\}}}{\pi\sqrt{P(x)-t^2}}\dd t.
\]
Here the integrand is defined to be zero for $t^2\ge P(x)$. We extend the density to $x=1$ and $x=2$ by continuity, assigning the value one at both endpoints. Its mass increases continuously and strictly from zero to one. Each layer is a positive multiple of the equilibrium density on the interval $P\ge t^2$, by factoring the quadratic in $x^2$. Its potential is constant there and strictly smaller outside by the sign of $\partial_xG=2y/(y^2-x^2)$. Integrating the layers proves the variational conditions with strict exterior inequality on the complement of $P\ge H^2$. This verifies the interval hypothesis at every interior mass.

At $q=1/2$ numerical integration gives $\tau_c\simeq0.71851521$ and $\tau_c'/(8m_3)\simeq0.812149$. With $d_j=n^{-1/2}$ and $k=(n+1)/2$ for odd $n$, direct diagonalization gives the following illustrative values. All columns use $\tau=1$. The final column gives the exterior trace bound.
\[
\begin{array}{rccc}
 n&\log(\lambda_k(C)/\lambda_k(\LT))&\|\Pi_k(C)-\Pi_k(\LT)\|_{\rm op}&
 \eps/(2(1-\rho)-\eps)\\ \hline
 7 &2.743\times 10^{-3}&5.766\times 10^{-4}&1.593\times 10^{-3}\\
 15&1.720\times 10^{-4}&3.627\times 10^{-5}&1.028\times 10^{-4}\\
 23&1.381\times 10^{-5}&2.900\times 10^{-6}&8.363\times 10^{-6}
\end{array}
\]
These finite computations are independent of the proofs. Below threshold a prefactor $2\pi$ with a half-index shift remains a numerical conjecture for the quadrature normalization. Scaling the amplitudes changes the prefactor. The individual eigenvalue problem in a shrinking window remains open here.

\paragraph{Minor sums in the critical window.}
Take $k=n/2$, $d_j=n^{-1/2}$ and $T=n\tau_c+(2nm_3)^{1/3}s$. The explicit density above satisfies the free interval hypothesis of \cite{Cauchy}. On the free side the deficit from one is a positive smooth factor times a square root at each simple endpoint, by expansion of the inverse cosine. The endpoints depend continuously on the mass. The grid and weights satisfy its other assumptions. Write $r_n(s)=Z_k(\LT(T))/Z_k(C)$. We used elementary symmetric functions of the eigenvalues at 110 and 165 decimal digits. The Airy column uses Gauss--Legendre quadrature on the two Hankel factors.
\[
\begin{array}{rcccc}
s&r_{20}&r_{60}&\text{extrapolation}&F_{\mathrm{TW},2}(s)\\ \hline
-3&0.023134&0.050575&0.075982&0.080320\\
-2&0.339388&0.381194&0.419900&0.413224\\
-1&0.804355&0.806186&0.807881&0.807214\\
0&0.972710&0.971037&0.969487&0.969373\\
1&0.997770&0.997638&0.997515&0.997505
\end{array}
\]
The diagnostic $(3^{2/3}r_{60}-r_{20})/(3^{2/3}-1)$ cancels a hypothetical $n^{-2/3}$ correction. Theorem~\ref{finite} does not guarantee such an expansion for the mixture. Code and raw values accompany the source.

\paragraph{Disclosure.} OpenAI ChatGPT and Anthropic Claude assisted with mathematical exploration, proof development, code development, numerical checks and review. ChatGPT also assisted with the preparation of this manuscript. The proofs have not been formally verified.

\end{document}